\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.06in,top=.92in,bottom=.87in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{mathpazo,amsmath,amssymb,amsthm,booktabs,array,microtype}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\hypersetup{pdftitle={A symplectic representative for the canonical class on the Craighero\textendash Gattazzo surface},
  pdfauthor={P. B. Kronheimer},
  pdfsubject={Canonical classes of numerical Godeaux surfaces}}
\newcommand{\PP}{\mathbb P}
\newcommand{\C}{\mathbb C}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PD}{\operatorname{PD}}
\newcommand{\OO}{\mathcal O}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\numberwithin{equation}{section}
\title{A symplectic representative for the canonical class\\
on the Craighero--Gattazzo surface}
\author{P. B. Kronheimer}
\date{December 2026}
\begin{document}
\maketitle

\begin{abstract}
We construct a smoothly embedded genus-two representative of the canonical
class on a simply connected Craighero--Gattazzo surface.
This attains the lower bound from the adjunction inequality.
The representative is also symplectic for a K\"ahler form and is a bisection
of the Dolgachev--Werner genus-two fibration. In a rational quotient, the
construction amounts to finding a sphere which meets six branch components
once each. Five intersections follow from the choice of a graph in
\(\PP^1\times\PP^1\). We compute the sixth from the quintic equation and
give an exact certificate for its uniqueness and sign.
\end{abstract}

\section{Introduction}\label{sec:intro}
Let \(X\) be a smooth minimal projective surface of general type.
What is the least genus of a connected, oriented, smoothly embedded
surface representing the Poincar\'e dual of \(K_X=c_1(\Omega_X^2)\)?
A transverse smooth section of the canonical bundle gives an embedded
representative, and tubes can join its components. This construction
gives little control over the genus.

On a projective surface \(b^+=1+2p_g\). When \(b^+>1\), a nonzero
holomorphic two-form therefore gives an effective canonical divisor.
For a reduced divisor, the singularities can be smoothed symplectically
by filling their links with local Milnor fibers. Components with
multiplicity can also be smoothed, since \(K_X\) is nef.\footnote{Smooth
the reduced components individually, using generic local levels so that
they meet in positive transverse double points. With their original
multiplicities the divisor pairs nonnegatively with each component.
Apply Donaldson--Smith \cite[Proposition~2.11]{DS}.}
When \(p_g=0\), the canonical linear system is empty.
For every connected smooth representative \(C\) of the canonical class,
the work of Morgan, Szab\'o and Taubes \cite{MST} gives the adjunction bound
\begin{equation}\label{eq:smooth-bound}
               2g(C)-2\ \ge\ C^2+K_X\cdot C=2K_X^2 .
\end{equation}
Indeed \(b^+=1\), and \(K_X\) has positive square and positive pairing
with a K\"ahler class. For \(K_X^2=1\), the smooth question is whether
one can attain genus two. Craighero and Gattazzo constructed a smooth
projective surface with these invariants by resolving a quintic in
\(\PP^3\) with four elliptic singularities \cite{CG}.

\begin{theorem}\label{thm:main}
On the Craighero--Gattazzo surface \(X\) specified in
Section~\ref{sec:quotient}, the canonical class \(K_X\) is Poincar\'e
dual to a connected, smoothly embedded surface \(C\) of genus two.
Moreover, \(C\) is symplectic for a K\"ahler form on \(X\), and the
genus-two fibration on \(X\) restricts to a double cover of the base
by \(C\) with six simple branch points.
\end{theorem}

A minimal surface of general type with \(p_g=q=0\) and \(K^2=1\)
is called a numerical Godeaux surface. The classical Godeaux example
is a free cyclic quotient of a smooth quintic and has fundamental group
of order five. Barlow constructed a simply connected numerical Godeaux
surface \cite{Barlow}. The Craighero--Gattazzo surface has ample
canonical class \cite{DW} and is simply connected \cite{RTU}, so
\(H_1(X;\Z)=0\). Since \(q=0\), an effective divisor even
\emph{homologous} to \(K_X\) would be linearly equivalent to it
and would give a nonzero holomorphic two-form.

There are already holomorphic curves of genus two on \(X\). They are
the fibers of the pencil \(\lvert3K_X-R\rvert\), where \(R\) is a
fixed rational curve of the involution. A fiber has square zero.
The canonical class has square one and meets a general fiber twice.
This suggests looking for a bisection. A second pencil,
\(\lvert4K_X-R\rvert\), makes the difference of the two fiber classes
equal to \(K_X\) before accounting for its five base points. On the
product of the two pencil lines, precisely this difference is
represented by the graph of an orientation-reversing diffeomorphism.
The choice of diffeomorphism controls the genus of its inverse image.

We take the diffeomorphism to be complex conjugation on \(\PP^1\)
followed by a M\"obius transformation. Its graph has signed intersection
number one with the image of \(R\), but additional pairs of intersections
would increase the genus of the double cover. Sections~\ref{sec:pencils}
and~\ref{sec:graph} give the two restricted pencils and certify that
the graph has a single transverse intersection with that image. The
resulting sphere on the resolved quotient and its lift are described in
Section~\ref{sec:lift}. For any prescribed K\"ahler form, a stability
theorem gives a symplectic representative smoothly isotopic to \(C\)
(Corollary~\ref{cor:forms}).

\subsection*{Acknowledgements}
This work was funded by a grant from the Simons Foundation
[\#14760-09, P.B.K.], as part of the \emph{Simons Collaboration
on New Structures in Low-Dimensional Topology}. PBK thanks the Simons
Foundation for arranging access to ChatGPT and OpenAI for a grant
of access through its \emph{ChatGPT for Academic Researchers} program.
In response to questions posed by PBK, ChatGPT proposed the graph
construction, derived the restricted pencils, wrote the code for the
exact intersection calculation, and drafted the manuscript.

\section{The resolved quotient and the two rulings}\label{sec:quotient}
Let \(S\subset\PP^3_{\C}\) be the quintic of Craighero and Gattazzo
\cite{CG} in the coordinates of Dolgachev and Werner \cite[\S2]{DW}.
It is smooth except at the four coordinate vertices, where it has
simple elliptic singularities of degree one. We take the model with
real coefficients whose equation is given in Section~\ref{sec:pencils}.
Let \(\pi:X\to S\) be its minimal resolution. Over each vertex the
exceptional set is a single smooth elliptic curve \(D_j\) of
self-intersection \(-1\), with \(j=0,\ldots,3\) indexing the vertices.

Cyclic permutation of the homogeneous coordinates preserves \(S\)
and has order four. Its square
\(\iota\) interchanges coordinates \(0,2\) and \(1,3\).
The line \(r=\{X_0+X_2=X_1+X_3=0\}\) lies on \(S\) and misses the
vertices. Its strict transform \(R\) is fixed pointwise by \(\iota\).
Writing \(H\) for the hyperplane class on \(S\), we have
\[
     K_X=\pi^*H-\sum_{j=0}^3 D_j,\qquad K_X^2=1,\qquad
     K_X\cdot R=1,\qquad R^2=-3 .
\]
Indeed \(H^2=5\) and each \(D_j\) has discrepancy \(-1\).
The last equality follows from adjunction on \(R\).
The canonical sections would be hyperplanes through all four vertices,
which gives \(p_g=0\) directly.

Besides \(R\), the involution has five isolated fixed points
\(Q_0,\ldots,Q_4\). Blow them up by \(\beta:X'\to X\) and denote the
exceptional curves by \(E_i\). At an isolated fixed point the
involution is \(-1\) in both complex coordinates, so the lift fixes
\(E_i\) pointwise. The quotient \(p:X'\to Y=X'/\iota\) is a finite
double cover of a smooth rational surface. Its branch divisor is the
disjoint union of the image of \(R\) and the five images of the \(E_i\).
We identify \(R\) with its inverse transform in \(X'\). These facts,
and the descriptions of the pencils used next, are from
\cite[\S3, Propositions~3.1 and 3.2, Remark~3.10]{DW}.

Put \(D_f=3K_X-R\) and \(D_g=4K_X-R\). Their intersections are
\[
         D_f^2=0,\qquad D_f\cdot D_g=2,\qquad D_g^2=5.
\]
The pencil \(\lvert D_f\rvert\) has no fixed part and square zero,
so it defines a morphism \(f:X\to\PP^1\). Its general fiber has
genus two by adjunction. The five base points of \(\lvert D_g\rvert\)
are the \(Q_i\). They are simple and one blowup at each resolves the
pencil, since the intersection of two general members has total
multiplicity five. Denote the resulting morphism by \(g':X'\to\PP^1\).
Together the pencils give the map
\begin{equation}\label{eq:maps}
 P=(f\circ\beta,g'):\ X'\ \xrightarrow{\ p\ }\ Y\
               \xrightarrow{\ \rho\ }\ Q=\PP^1\times\PP^1 .
\end{equation}
The involution acts trivially on the two pencil lines. The map \(P\)
has generic degree two, so the induced morphism \(\rho\) is birational.
In particular, it is an isomorphism away from finitely many points
of its target and their inverse images.

Let \(U=\operatorname{pr}_1^*c_1(\OO(1))\) and
\(V=\operatorname{pr}_2^*c_1(\OO(1))\). Thus \(U\) is the class of a
fiber of the \emph{first} projection. On \(X'\) we have
\begin{equation}\label{eq:pencils-pullback}
            P^*U=\beta^*D_f,\qquad
            P^*V=\beta^*D_g-\sum_{i=0}^4 E_i .
\end{equation}
Each \(E_i\) maps isomorphically to the vertical ruling over \(f(Q_i)\).
These five rulings are distinct. The remaining branch component has
image \(B=P(R)\), with normalization map
\[
                 R\simeq\PP^1\longrightarrow B,\qquad z\longmapsto(F(z),G(z)).
\]
The two maps have degrees \(D_f\cdot R=6\) and \(D_g\cdot R=7\).
Their degrees are coprime, so this parametrization has degree one onto
its image. A graph over the first factor meets each vertical ruling once.
It remains to find a graph with precisely one intersection with \(B\).

\section{The two pencils on the fixed line}\label{sec:pencils}

We compute coordinates on the two targets of the double-cover map. The
choice matters because the matrix defining the graph uses these coordinates.
The coefficients of the quintic lie in the cubic field $k=\Q(u)$
with $u^3+u^2=1$. To specify our complex surface, we use the unique
real embedding of $k$, taking $u$ to be the positive real root.
In homogeneous coordinates $[X_0:X_1:X_2:X_3]$ the equation of
Dolgachev and Werner \cite[\S2]{DW} is $\Phi=0$, where
\begin{align*}
 \Phi=\sum_{\rm cyc}\bigl(&X_0^3(X_1+bX_2+aX_3)^2
      +cX_0^2X_1X_2X_3+dX_0^2X_1^2X_2\\
      &\hspace{19mm}+eX_0^2X_1^2X_3+fX_0^2X_1X_2^2\bigr).
\end{align*}
The sum runs over the four cyclic shifts of the indices. Its coefficients are
\[
\begin{aligned}
 a&=u^2,&
 b&=-\frac{u^2-u+1}{2u^2-4u+1},&
 c&=-\frac{34u^2-18u-7}{29u^2+22u-33},\\
 d&=\frac{7u^2+4u-6}{3u-2},&
 e&=-\frac{3u^2+6u-8}{3u^2+u-2},&
 f&=-\frac{225u^2-156u-10}{5u^2+212u-163}.
\end{aligned}
\]
Multiplying $\Phi$ by $49$ and reducing the coefficients by $u^3=1-u^2$
gives the integral equation in \cite[(2.1)]{RTU} with $r=u$ there.
The fixed line $r$ has parametrization
\[
 [s:t]\longmapsto [s:t:-s:-t].
\]
We use $z=t/s$ on its affine chart and identify $R$ with $r$.

\subsection*{Equations for the sections}
Since $K_X=\pi^*H-\sum_{j=0}^3 D_j$ \cite[(2.1)]{DW},
a section of $nK_X-R$, for $n=3$ or $4$, is represented by a
degree-$n$ polynomial $P$ vanishing on $r$ whose exceptional order at
each $D_j$ is at least $n$. Indeed, $S$ is normal, and restriction identifies
the degree-$n$ polynomials on $\PP^3$ with $H^0(S,\mathcal O_S(n))$ in
these degrees, by the hypersurface exact sequence.

The exceptional orders can be imposed by linear equations. At the first
coordinate point substitute
\[
 (X_0,X_1,X_2,X_3)=(1,\zeta-b\eta-a\xi+h\xi^2,\eta,\xi),
 \qquad h=(-5+3u+6u^2)/7,
\]
and give $\xi,\eta,\zeta$ weights $1,2,3$. To find the shift $h$, first
put $h=0$. The term $\xi^2\zeta$ then has coefficient
$(10-6u-12u^2)/7$. Restoring the shift adds $2h$ to this coefficient
from the term $\zeta^2$ and cancels it. Direct expansion of $\Phi$ now has
no term below weight six. Its weight-six part is monic quadratic in
$\zeta$. After completing the square and setting $\xi=1$, the residual
cubic in $\eta$ has leading coefficient and discriminant
\[
 \frac{139-47u-17u^2}{343},\qquad
 \frac{-14760159+19177678u+7738665u^2}{1882384},
\]
respectively, both nonzero. Thus the weighted initial sextic is smooth on
the chart $\xi\ne0$. On $\xi=0$ its equation is $\zeta^2+
(139-47u-17u^2)\eta^3/343=0$, which is smooth there and misses the two
quotient points of $\PP(1,2,3)$. The weighted blowup therefore resolves the
singularity with this elliptic curve as its exceptional divisor. Its
discrepancy is $1+2+3-1-6=-1$. Since the initial relation has weight six,
a nonzero initial term of weight less than $n$ cannot vanish identically on
the exceptional curve. Thus the order condition is exactly vanishing of
all coefficients of monomials of weight less than $n$. The other three
points give the cyclically shifted substitutions.

For clarity, take one unknown for each coefficient of a degree-$n$
monomial in $P$. At each coordinate point the coefficients to set equal to
zero are those of
\[
\begin{array}{c|l}
 n & \text{local monomials}\\ \hline
 3 & 1,\ \xi,\ \xi^2,\ \eta\\
 4 & 1,\ \xi,\ \xi^2,\ \eta,\ \xi^3,\ \xi\eta,\ \zeta .
\end{array}
\]
Add the $n+1$ equations that the binary form $P(s,t,-s,-t)$ is zero.
For $n=3$ this gives 20 equations on 20 coefficients, of rank 18 over
$k$. For $n=4$ it gives 33 equations on 35 coefficients, of rank 33.
Each kernel therefore gives the full two-dimensional space of sections.
With columns indexed in increasing lexicographic order of the exponent
tuples, the free columns are $(1,2,0,0),(2,1,0,0)$ for the cubics and
$(2,1,1,0),(2,2,0,0)$ for the quartics. Appendix~\ref{app:ambient}
gives the resulting four homogeneous polynomials.

\subsection*{Restriction after removing the fixed line}
Write $\Phi_j=\partial\Phi/\partial X_j$ and $P_j=\partial P/\partial X_j$.
Along $r$ one has $\Phi_0=\Phi_2$ and $\Phi_1=\Phi_3$ by invariance under
the order-two shift and the even degree of the derivatives of $\Phi$.
The vector $(\Phi_1,-\Phi_0,\Phi_1,-\Phi_0)$ is tangent to the quintic
there. It is everywhere transverse to the line, since the quintic is smooth
along $r$ and the tangent space of the affine cone on $r$ consists of
vectors $(v,w,-v,-w)$. Differentiating a section along this vector gives
the restriction after dividing out the fixed component $r$. In homogeneous
coordinates the resulting binary form is
\[
 L_P(s,t)=\bigl((P_0+P_2)\Phi_1-(P_1+P_3)\Phi_0\bigr)(s,t,-s,-t).
\]
Indeed, a local equation for $r$ in $S$ has nonzero derivative along this
vector, giving the same local factor for every $P$ in the pencil.
The degree of $L_P$ is $(n-1)+4=n+3$.

For each kernel basis apply $P\mapsto L_P(1,z)$, arranging coefficients by
increasing powers of $z$. Take the reduced row echelon form of the two
rows. Each normalized pair starts with columns $(1,0)^T$ and $(0,1)^T$.
Multiply both rows by 6 in degree three and by 766 in degree four, and
denote the resulting pairs by $F=(F_0,F_1)^T$ and $G=(G_0,G_1)^T$.
The tables give the coefficients of the \emph{scaled} pairs. Each triple
$(A,B,C)$ denotes $A+Bu+Cu^2$.
\[
\begin{array}{r|r@{\qquad}r}
 j &[z^j]F_0 &[z^j]F_1\\ \hline
 0 &(6,0,0)&(0,0,0)\\
 1 &(0,0,0)&(6,0,0)\\
 2 &(36,74,48)&(-21,-23,-15)\\
 3 &(48,72,64)&(-24,-24,-16)\\
 4 &(0,-18,-34)&(3,3,7)\\
 5 &(84,100,32)&(-30,-40,-20)\\
 6 &(-30,-40,-20)&(12,16,8)
\end{array}
\]
\[
\begin{array}{r|r@{\qquad}r}
 j &[z^j]G_0 &[z^j]G_1\\ \hline
 0 &(766,0,0)&(0,0,0)\\
 1 &(0,0,0)&(766,0,0)\\
 2 &(-5818,-3974,-4891)&(1339,3507,1623)\\
 3 &(-7823,-12630,-6708)&(2334,5454,3561)\\
 4 &(9993,11622,11154)&(-2536,-5800,-2541)\\
 5 &(-9357,-11784,-6076)&(4186,3378,1255)\\
 6 &(9903,12924,5890)&(-3456,-4236,-2901)\\
 7 &(-3456,-4236,-2901)&(1057,1765,1113)
\end{array}
\]
One short check for common roots is to reduce the scaled tables
modulo $11$ at $u=2$, which satisfies $u^3+u^2=1$ in $\mathbb F_{11}$.
For $F_0,F_1$ the Euclidean algorithm ends in the constant $2$, and
for $G_0,G_1$ it ends in $8$ (using ordinary remainders without monic
rescaling). The degrees are preserved and the leading-coefficient
rows exclude a common zero at infinity. Thus the homogeneous
resultants are nonzero already over $k$, and
$[F_0:F_1]$ and $[G_0:G_1]$ have degrees six and seven. These are the
two restrictions to $R$ of $|3K_X-R|$ and $|4K_X-R|$ in the chosen
coordinates. The accompanying file \texttt{derive\_cg\_pencils.py}
performs the weighted expansion, both kernel and row reductions, and the
two gcd checks using exact arithmetic in $k$.

\section{A graph meeting the branch curve once}
\label{sec:graph}

Write $F=(F_0,F_1)^t$ and $G=(G_0,G_1)^t$ for the binary forms of
degrees $6$ and $7$ in Section~\ref{sec:pencils}. We use their integral
scalings, in which $F_0(0)=6$ and $G_0(0)=766$. The normalization of
the rational branch curve maps to $\PP^1\times\PP^1$ by
$z\longmapsto ([F(z)],[G(z)])$. Consider the matrix
\[
 M=\begin{pmatrix}100&251+28\mathrm i\\311+25\mathrm i&782+130\mathrm i
 \end{pmatrix},\qquad \det M=839-1983\mathrm i.
\]
For a point $([s],[t])$ of the product, with $s,t$ column vectors, the equation
$t^\top M\overline s=0$ defines the graph $\Gamma$ of an
antiholomorphic automorphism of $\PP^1$. Indeed, if
$M\overline s=(a,b)^t$, the unique solution is $[t]=[-b:a]$.
Orient $\Gamma$ by its projection to the first factor.
The matrix was found by testing candidate graphs numerically, using
boundary winding numbers on a grid in each chart of the normalization.
The following verification starts with the displayed integer entries.

\begin{proposition}\label{prop:graph-certificate}
The section $H(z)=G(z)^tM\overline{F(z)}$ has exactly one zero on
$\PP^1$. The zero is transverse and has positive local index.
\end{proposition}

\begin{proof}
In the chart $w=1/z$, replace each polynomial $F_j(z)$ by
$w^6 F_j(1/w)$ and each $G_j(z)$ by $w^7 G_j(1/w)$. Thus the second
local expression for $H$ is $w^7\overline w^{\,6}H(1/w)$.
These are the local expressions of a smooth section of
$\mathcal O(7)\otimes\overline{\mathcal O(6)}$, of first Chern
number $7-6=1$. It suffices to show that the real Jacobian determinant
of $H$ is positive at each zero. This also gives the geometric
intersection sign. The graph equation is complex linear and of first
order in a transverse coordinate in the second factor, so its target
has the oriented normal direction of $\Gamma$.

Use the square $[-1,1]^2$ in each of the two complex charts. They
cover $\PP^1$ because one of $|z|,|w|$ is at most one, with the chart
origins covering $0$ and $\infty$. On either square write $P+\mathrm i Q=H(x+\mathrm i y)$.
The following table gives a partition into boxes on each of which
either one of $P,Q$ has strict constant sign, or
$P_xQ_y-P_yQ_x$ is strictly positive.
The depth counts successive single-coordinate bisections.
\[
\begin{array}{c|rrrrrrr|c}
 &\multicolumn{7}{c|}{\text{boxes excluded by a strict sign, by depth}}&
       \text{positive-Jacobian boxes}\\
 \text{chart}&3&4&5&6&7&8&9&\\ \hline
 z&3&6&2&7&8&1&6&0\\
 w&3&5&5&4&8&6&2&1\ \text{at depth }8
\end{array}
\]
The one positive-Jacobian box is
$[-1/8,0]\times[3/4,7/8]$ in the $w$ chart.
For an additional check, the derivative bounds on this box imply
\[
 10^{-6}P_x>10.4,\qquad 10^{-6}Q_y>5.4,\qquad
 10^{-6}P_y<0.16,\qquad 0<10^{-6}Q_x<12.1.
\]
In particular its determinant exceeds $5.4\cdot10^{13}$ for the
integral scalings specified above. The certificate computation
below gives the table and the bounds using rational operations.
Every zero is consequently regular and has index $+1$.
The sum of the indices is $1$, proving the proposition.
\end{proof}

\subsection*{Reproducing the certificate}

Put $N=13$ and $S=2^{80}$. To initialize a chart, take the coefficient
lists of $F_j,G_j$ in increasing powers, reversing each list for the
$w$ chart. Expand
\[
  \sum_{a,b=0}^{1}\sum_{k=0}^7\sum_{\ell=0}^6
       M_{ab}\,G_{a,k}F_{b,\ell}
       (x+\mathrm i y)^k(x-\mathrm i y)^\ell
       =P(x,y)+\mathrm i Q(x,y).
\]
The coefficients belong to $\Z[u]$, where $0<u<1$ and $u^3=1-u^2$.
Products are reduced by this identity before the real embedding is
enclosed. For each of $P,Q$ write $C_{k\ell}$ for the coefficient of
$x^k y^\ell$, padding the array with zeros to bidegree $(N,N)$.

Use the tensor product of the Bernstein basis
$B_i^N(s)=\binom Ni s^i(1-s)^{N-i}$ in
$s=(x+1)/2$, $t=(y+1)/2$. Its coefficient array is
\[
 D_{ij}=\sum_{k,\ell=0}^N T_{ik}C_{k\ell}T_{j\ell},\qquad
 T_{ik}=\sum_{r=0}^{\min(i,k)}
 \binom kr 2^r(-1)^{k-r}\frac{\binom ir}{\binom Nr}.
\]
This follows by expanding $(2s-1)^k$ and using the degree-$N$
Bernstein coefficients $\binom ir/\binom Nr$ of $s^r$.
Compute $D_{ij}$ exactly as $a+bu+cu^2$ with $a,b,c\in\Q$.
Bisect $[0,1]$ at its midpoint $m$ for $100$ steps, retaining the upper
half if $m^3+m^2<1$ and the lower half otherwise. Denote the result by
$[l,h]$. Enclose $D_{ij}$ in $[L,U]=a+b[l,h]+c[l^2,h^2]$ by interval
arithmetic. Store this coefficient as the integer interval
$[\lfloor SL\rfloor,\lceil SU\rceil]$. All subsequent coefficient
intervals are in units of $1/S$.

For a coefficient array $A$, let $\operatorname{range}(A)$ be the
smallest interval containing all its coefficient intervals. The
Bernstein basis is nonnegative and sums to one, so this interval
encloses the range of the represented polynomial in the stored units.
Define $D_x(A)$ to be the interval hull of
$A_{i+1,j}-A_{ij}$ over all adjacent pairs, and $D_y(A)$ similarly
along the other index. For a box of widths $h_x,h_y$, the derivative
in the $x$ direction lies in $N D_x(A)/(S h_x)$, and likewise in
the $y$ direction. This is the Bernstein derivative formula on the
rescaled box. Interval subtraction means
$[a,b]-[c,d]=[a-d,b-c]$, and an interval product takes the minimum
and maximum of the four endpoint products.

To split an array at its midpoint along one coordinate, apply the
following rule to each coefficient line along that coordinate. Begin
with its $N+1$ intervals. Repeatedly replace each pair of adjacent
intervals $[a,b],[c,d]$ by
\[
  [\lfloor(a+c)/2\rfloor,\ \lceil(b+d)/2\rceil]
\]
until a single interval remains. The first entry at every level,
starting with the original line, gives the coefficients on the lower
half. The last entry at every level, read in reverse order, gives
the coefficients on the upper half. This is de Casteljau subdivision
with outward rounding. Write $A_0,A_1$ for the two resulting arrays.

The following pseudocode uses $A,B$ for the coefficient arrays of
$P,Q$. The index $d$ is the subdivision depth. Invoke
$\mathrm{visit}(A,B,0)$ once for each chart.
\begin{verbatim}
visit(A,B,d):
    if 0 is outside range(A) or 0 is outside range(B):
        record one sign exclusion at depth d
        return
    I = Dx(A) * Dy(B)
    J = Dy(A) * Dx(B)
    if lower(I) > upper(J):
        record one positive-Jacobian box at depth d
        return
    if d == 9: report an unresolved box and stop
    axis = x if d is even, y otherwise
    split A and B along axis, giving A0,A1 and B0,B1
    visit(A0,B0,d+1)
    visit(A1,B1,d+1)
\end{verbatim}
The determinant test removes a common positive factor
$N^2/(S^2h_xh_y)$ from its two terms. The final unresolved-box test
is never reached. Numbering a lower half $0$ and an upper half $1$,
the path to the single determinant box is $01111110$.

\section{The sphere on the quotient and the canonical surface}\label{sec:lift}
Let \(T\subset Q\) consist of the images of the exceptional curves
of \(\rho\), the singular points of \(B\), and the intersections of \(B\)
with the five special rulings. This is a finite set. We may perturb \(M\)
arbitrarily slightly among invertible complex matrices so that
\(\Gamma\cap T=\varnothing\). Indeed, at a prescribed point \(([s],[t])\)
the condition \(t^\top M\overline{s}=0\) cuts out a proper complex hyperplane
in matrix space. Proposition~\ref{prop:graph-certificate} persists under
such a perturbation. The implicit function theorem continues the simple
zero on the normalization, and compactness bounds the norm of the
section away from zero outside a neighborhood of that point. The
perturbed graph thus meets \(B\) once, in its smooth locus. It meets
each special ruling once with positive sign since it is oriented by the
first projection. These six points are distinct.

The inverse image \(\Sigma=\rho^{-1}(\Gamma)\) is an embedded sphere
in \(Y\). Write \(\PD\) for the map taking an oriented cycle to its
integral cohomology class. The degrees of the projections on \(\Gamma\)
are \(+1,-1\), respectively. As \(U^2=V^2=0\) and \(UV=1\) on \(Q\),
\begin{equation}\label{eq:graph-class}
   \PD[\Gamma]=V-U,\qquad
   p^*\PD[\Sigma]=P^*(V-U)=\beta^*K_X-\sum_i E_i .
\end{equation}
The second equality uses \eqref{eq:pencils-pullback}. All exceptional
curves that appear in cohomology formulas denote their Poincar\'e duals.

\subsection*{The class in the double plane}
Dolgachev and Werner also identify \(Y\) with the resolution of a
double-plane branch configuration \cite[Theorems~3.7 and 4.1]{DW}.
The plane branch curve \(W\) has degree ten, a quadruple point \(q\),
and five triple points \(p_i\) at each of which there is a further
infinitely near triple point \(p'_i\), \(0\le i\le4\). Blow up all
eleven points. Use \(h\) for the total transform of a line and
\(e_q,e_i,e'_i\) for the total exceptional classes over \(q,p_i,p'_i\),
respectively. In this orthogonal basis \(h^2=1\) and every exceptional
class has square \(-1\). The six components of the branch divisor on \(Y\)
are \(\overline W\), the strict transform of \(W\), and the five strict
exceptional curves \(Z_i\) above \(p_i\). Their classes are
\[
   [\overline W]=10h-4e_q-3\sum_i(e_i+e'_i),\qquad [Z_i]=e_i-e'_i .
\]
Here and below we identify divisor classes with cohomology classes.
The first exceptional curve over a triple point enters the branch
divisor because its multiplicity is odd. At the infinitely near point
the strict transform and this exceptional curve have total multiplicity
four, so the new exceptional curve is unbranched.

Let \(A=2h-e_q-\sum_i e_i\). Its square is \(-2\) and it pairs to
one with each branch component. The sphere above represents exactly
this class. Indeed, applying the canonical bundle formula to \(p\) gives
\[
 \begin{aligned}
 K_{X'}&=p^*\!\left(K_Y+\tfrac12\bigl(\overline W+\textstyle\sum_i Z_i\bigr)\right)
        =p^*\!\left(2h-e_q-\textstyle\sum_i e'_i\right),\\
 p^*A&=K_{X'}-2\textstyle\sum_i E_i
        =\beta^*K_X-\textstyle\sum_iE_i ,
 \end{aligned}
\]
where \(p^*Z_i=2E_i\) and \(K_{X'}=\beta^*K_X+\sum_iE_i\).
The transfer identity \(p_!p^*=2\) makes \(p^*\) injective over \(\Q\),
and \(H^2(Y;\Z)\) is torsion-free by the blowup description.
Equation~\eqref{eq:graph-class} therefore gives \(\PD[\Sigma]=A\)
integrally. In the plane description the six proper points \(q,p_0,\ldots,p_4\)
lie on no algebraic conic \cite[Theorem~3.7]{DW}. Passing to the two
rulings provided the freedom to realize the required incidences smoothly.

\subsection*{The branched lift and blowdown}
Set \(C'=p^{-1}(\Sigma)\). Near a branch intersection choose holomorphic
coordinates on the cover and quotient in which
\[
       p:(s,w)\longmapsto(s,b)=(s,w^2).
\]
The branch component is \(b=0\). Since the intersection is transverse,
\(\Sigma\) is locally \(s=\phi(b)\) for a smooth function of the
two real coordinates of \(b\). The intersection sign says that \(b\)
is a positive parameter on the sphere. The lift is the smooth disk
\[
                         w\longmapsto(\phi(w^2),w).
\]
Its tangent at \(w=0\) is the complex \(w\)-line with its complex
orientation. The meridian of any one branch point exchanges the two
sheets, so \(C'\) is connected. The six simple branch points give
\(\chi(C')=2\chi(S^2)-6=-2\). Moreover \(p\) is transverse to
\(\Sigma\) even at a ramification point, since its image tangent is
the branch tangent there. Pullback of the oriented Thom class gives
\(\PD[C']=p^*\PD[\Sigma]\). The orientation agrees with the covering
orientation away from ramification and extends across the disks above.

Each \(E_i\) meets \(C'\) in a single point. The tangent line just
calculated is transverse to \(E_i\). The derivative of the holomorphic
blowdown \(\beta\) has kernel \(TE_i\) there, as is seen from
\((v,t)\mapsto(v,vt)\) with \(E_i=\{v=0\}\). It carries the tangent
of \(C'\) isomorphically to a positive complex line. The restriction
\(\beta|_{C'}\) is consequently an injective immersion of a compact
surface and hence an embedding. Its image \(C\) has genus two and
\(\PD[C]=K_X\) by \eqref{eq:graph-class} and pushforward under
\(\beta\). Since \(\rho|_\Sigma\) identifies \(\Sigma\) with a graph,
\(f|_C\) is an orientation-preserving branched double cover of \(\PP^1\).

\subsection*{The symplectic form}
Fix a K\"ahler form \(\kappa\) on \(X\) and a positive area form
\(\omega_{\rm FS}\) on \(\PP^1\). The form \(f^*\omega_{\rm FS}\)
restricts to a positive form on the complement of the six ramification
points of \(C\), and vanishes on the tangent planes there.
At these points \(\kappa|_C>0\) by the complex tangent calculation.
Positivity persists on neighborhoods of the six points. On the compact
complement the ratio of \(\kappa|_C\) to \(f^*\omega_{\rm FS}|_C\) is
bounded below. It follows that
\[
                       \omega_\lambda=\kappa+\lambda f^*\omega_{\rm FS}
\]
is positive on \(C\) for all sufficiently large \(\lambda\). It is
K\"ahler on \(X\) for every \(\lambda\ge0\), since \(f\) is holomorphic.
This proves Theorem~\ref{thm:main}.

\begin{corollary}\label{cor:forms}
The minimum genus of a connected, oriented, smoothly embedded
representative of \(\PD^{-1}K_X\) is two. For every K\"ahler form
\(\omega\) on \(X\), there is an \(\omega\)-symplectic surface smoothly
isotopic to \(C\).
\end{corollary}
\begin{proof}
The genus-two embedding in Theorem~\ref{thm:main} attains the lower
bound \eqref{eq:smooth-bound}.
For the second assertion, \(b^+(X)=1+2p_g(X)=1\). The K\"ahler forms
\(\omega_\lambda\) and \(\omega\) are joined by their convex combinations,
and \([\omega]\cdot K_X>0\) since \(K_X\) is ample. Apply the stability
theorem of Dorfmeister, Li and Wu to the single connected
\(\omega_\lambda\)-symplectic surface \(C\) \cite[Theorem~1.3]{DLW}.
\end{proof}

\subsection*{Verification files}
The two coefficient tables and the subdivision rules in
Sections~\ref{sec:pencils} and~\ref{sec:graph} specify the finite
calculation. An implementation accompanies the paper. With
\texttt{derive\_cg\_pencils.py} and \texttt{verify\_cg\_sphere.py} in the
same directory, run
\begin{center}
\texttt{python verify\_cg\_sphere.py -{}-derive -{}-details}
\end{center}
using Python 3.9 or later. The program uses integer and rational
arithmetic from the standard library. It first derives the tables
from the quintic and compares every entry, then certifies 33 sign
exclusions in each chart and checks the four derivative bounds on the
remaining box in the reciprocal chart.
Running \texttt{python derive\_cg\_pencils.py} separately prints
both tables in the order used here.

\appendix
\section{Homogeneous generators for the two pencils}\label{app:ambient}
Here are the two cubics and two quartics before restriction to the
fixed line. They also give a direct way to compute \(F,G\) by
differentiation. For a string \(\alpha=abcd\), put
\[
 m_\alpha=X_0^a X_1^b X_2^c X_3^d,\qquad
 m_\alpha^\pm=m_\alpha\pm m_{cdab}.
\]
In degree three use \(m_\alpha^+\), and in degree four use
\(m_\alpha^-\). This convention records the action of the order-two
shift on each kernel. For each \(n\), the two columns give the
coefficients of a basis \(P^{(n)}_0,P^{(n)}_1\) in these monomials.
Triples denote coefficients in the basis \(1,u,u^2\), and a dash
denotes zero.
\[
\begin{array}{c@{\;}r@{\;}r@{\qquad}c@{\;}r@{\;}r}
\toprule
\multicolumn{3}{c}{\text{Cubics}} & \multicolumn{3}{c}{\text{Quartics}}\\
\alpha & P^{(3)}_0 & P^{(3)}_1 & \alpha & P^{(4)}_0 & P^{(4)}_1\\
\midrule
0012&(7,0,0)&\text{---}&0022&\text{---}&(-35,0,0)\\
0021&\text{---}&(7,0,0)&0112&(35,0,-35)&(35,-35,-105)\\
0102&(4,6,5)&\text{---}&0121&(28,56,49)&(-42,-14,-21)\\
0111&(7,14,14)&(1,-2,3)&0211&(28,-14,14)&(23,-74,-1)\\
0120&\text{---}&(0,0,7)&0220&(7,49,21)&(-28,14,-14)\\
0210&(7,7,0)&\text{---}&1012&(-28,-21,21)&(-63,-21,56)\\
1011&(4,-1,-2)&(0,14,7)&1021&(-35,0,0)&\text{---}\\
1020&\text{---}&(1,5,3)&1120&(42,49,-14)&(2,-11,-29)\\
\bottomrule
\end{array}
\]
The kernel bases with free entries \((1,0)\) and \((0,1)\) have been
multiplied by \(7\) and \(35\) in degrees three and four, respectively.
Substitute each \(P^{(n)}_j\) into the formula for \(L_P\) in
Section~\ref{sec:pencils}. Row-reducing the two resulting polynomials
and scaling as in that section gives the coordinates used for \(M\).

\end{document}